\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,graphicx,xcolor,booktabs,hyperref}
\definecolor{link}{RGB}{0,0,145}
\hypersetup{hypertexnames=false,unicode=true,colorlinks=true,allcolors=link,
 pdfauthor={Zhongshu Li},pdftitle={Dyadic Limits for Maximal Cliques in Paley Graphs},
 pdfsubject={Extremal combinatorics over finite fields},pdflang={en},pdfkeywords={Paley graph, maximal clique, finite field, density spectrum},
 bookmarksopen=true,bookmarksnumbered=true}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}

\numberwithin{equation}{section}

\theoremstyle{definition}

\newcommand{\Hd}[1]{\par\medskip\noindent\textbf{#1}\quad}
\newcommand{\refn}[1]{\unskip\nobreak\hspace{.06em}\textsuperscript{\normalfont\scriptsize\hyperlink{ref#1}{[#1]}}}
\newcommand{\first}[1]{\hypertarget{cite#1}{}\refn{#1}}
\begin{document}
\pdfbookmark[0]{Dyadic Limits for Maximal Cliques in Paley Graphs}{title}
\begin{center}
\vspace*{9pt}
{\fontsize{17.28}{22}\selectfont Dyadic Limits for Maximal Cliques in Paley Graphs\par}
\vspace{10pt}
{\large\hypersetup{urlcolor=black}\href{https://orcid.org/0009-0000-8241-0182}{Zhongshu Li}\par}
\vspace{2pt}
{\normalsize\hypersetup{urlcolor=black}\href{https://www.goldbach.tech/}{Our Goldbach Community}\par}
\end{center}
\vspace{3pt}
\begin{abstract}
Let \(S_q\) be an inclusion-maximal clique in the Paley graph of
order \(q^2\). Martin and Yip asked which limits of \(|S_q|/q\)
can occur as \(q\) runs through the odd prime powers. We prove
that these limits are exactly \(\{0,1,1/2,1/4,1/8,\ldots\}\). This settles the quadratic case of their Conjecture~6.4.
Their constructions give all the stated limits. We prove the converse
by finding a subfield line in a reciprocal coordinate system. For each
fixed positive integer \(k\) and all sufficiently large \(q\), a maximal
clique with more than \(q/k\) vertices then consists of at most
\(2\lfloor\log_2 k\rfloor\) exterior points and all their common
neighbors on the line. Each distinct conjugate pair represented
outside the line halves the limiting density. The argument is uniform in
the characteristic. We formalize the structure theorem and the limit
set in Lean~4.
\end{abstract}

\section{The problem and the answer}

Can a maximal clique in the Paley graph of order \(q^2\) have size
asymptotic to \(q/3\)? The subfield
\(\mathbb F_q\) gives a clique of size \(q\).
Keeping only the neighbors on that line of a point outside it yields
about \(q/2\). With two suitably chosen points the count drops to
about \(q/4\). Why should an arbitrary maximal clique respect the same
successive halvings?

Let \(q=p^e\) be an odd prime power, \(L=\mathbb F_q\) and
\(E=\mathbb F_{q^2}\). Distinct \(z,w\in E\) are adjacent in \(P(q^2)\)
when \(z-w\) is a square in \(E\). Write \(\mathcal D_q\) for the finite
set of ratios \(|S|/q\) as \(S\) runs over the inclusion-maximal cliques.
Every nonzero element of \(L\) is a square in \(E\). Conversely, for a
nonsquare \(\lambda\in E\), the map \((z,w)\mapsto z+\lambda w\)
is injective on \(S^2\), since an equality between two distinct pairs
would express \(\lambda\) as a quotient of squares. Thus \(q\) is the
maximum size.

\begin{theorem}[Martin--Yip conjecture for \(d=2\)]\label{th:limits}
The set of subsequential limits of \(x_q\in\mathcal D_q\), allowing all
choices of \(x_q\) as \(q\to\infty\), is exactly
\[
                    \mathcal D=\{0\}\cup\{2^{-t}:t\in\mathbb Z_{\ge0}\}.
\]
\end{theorem}

Martin and Yip\first{1} singled out this case just after
Conjecture~6.4. Their general conjecture concerns power residues of
index \(d\) over an extension of degree \(d\). Here both numbers are
two. Their Theorem~1.4 gives every fixed positive level, and hence zero
by a diagonal choice. They trace the quadratic construction to work on
blocking sets by Hirschfeld and Sz\H onyi\first{2} and by
Sz\H onyi.\first{3} The issue is to exclude all other limits.

\Hd{The inverse question.}
Blokhuis\first{4} classified the cliques of size \(q\).
Baker, Ebert, Hemmeter and Woldar\first{5} studied the next size.
The gap theorem in our earlier paper\first{6} places every smaller
maximal clique at or below \((q+(q\bmod 4))/2\). This excludes limits in
\((1/2,1)\) and leaves the question about \(1/3\) untouched.
Brouwer, Goryainov, Shalaginov and Yip\first{7} analyze the cliques
obtained from one exterior point and its neighbors on a line.
Martin and Yip's Theorem~1.3 counts common neighbors once the line
and the exterior points are given. We will recover both from the
clique itself.

For distinct \(a,u,v\in S\), put
\begin{equation}\label{eq:chart}
 I_a(z)=
 \begin{cases}(z-a)^{-1}&z\ne a,\\0&z=a,\end{cases}
 \qquad
 g(z)=\frac{I_a(z)-I_a(u)}{I_a(v)-I_a(u)}.
\end{equation}
We call \(g\) a reciprocal chart. It preserves size and maximality
on cliques containing the three points. Indeed, for \(z,w\ne a\)
the new difference before rescaling is
\((w-z)/((z-a)(w-a))\), and differences with the image of \(a\) are
squares as well. The rescaling divisor is a nonzero square. Given an extension of
\(g(S)\), undo the affine normalization. The resulting clique contains
\(I_a(a)=0\), so inversion at zero followed by translation by \(a\)
gives an extension of \(S\). For inversion on a neighborhood see
Brouwer et~al.\refn{7}

\begin{theorem}[Structure at positive density]\label{th:inverse}
Fix positive integers \(k,b\). For all sufficiently large \(q\) and
each maximal clique \(S\) of size \(n>q/k\) there is a reciprocal
chart with \(Z=g(S)\) and a set \(V\subseteq Z\setminus L\) such that,
writing \(\bar v=v^q\) and \(t=|V|\), we have
\begin{align}
 V\cap\bar V&=\varnothing,\qquad
 Z\setminus L\subseteq V\cup\bar V,\qquad 2^t\le k,\label{eq:reps}\\
 Z\cap L&=\{x\in L:x\text{ is adjacent to every }v\in V\},\label{eq:exact}\\
 \left|n/q-2^{-t}\right|&\le 1/b.\label{eq:error}
\end{align}
In particular, at most \(2\lfloor\log_2 k\rfloor\) vertices lie
outside the line, independently of \(b\).
\end{theorem}

Theorem~\ref{th:inverse} gives a positive-density form of the picture
suggested in Martin and Yip's Remark~6.3. The exponent counts
conjugate pairs actually represented in the chart. For example,
for large \(q\), a maximal clique of size greater than \(q/8\)
has a chart with at most three such pairs. We do not classify
the orbits of maximal cliques under graph automorphisms.

\Hd{Plan of proof.}
We first show how a line with more than \(4\lfloor\sqrt q\rfloor\) points
determines the density. Finding that line takes most of the proof.
We interpolate at ordered pairs of vertices and force a low-degree
curve through \((z,z^q)\). Two features make the argument work even
when \(p\) stays fixed. We vary the order of a Hasse derivative with the
coefficient under consideration, and we isolate one term at a pole
by separating two blocks of base-\(p\) digits. A determinant on two
copies of a component of the curve then gives a fractional linear
relation, which \eqref{eq:chart} turns into the required line.

\section{From one line to the spectrum}\label{sec:count}

For \(v\in E\setminus L\) write \(f_v(X)=(X-v)(X-\bar v)\) and
\(\eta_v(x)=\chi(f_v(x))\), where \(\chi\) is the quadratic character
of \(L\). The norm identity
\[
 f_v(x)^{(q-1)/2}=(x-v)^{(q^2-1)/2}\qquad(x\in L)
\]
shows that \(x\) is adjacent to \(v\) precisely when \(\eta_v(x)=1\).
Conjugates give the same test. For \(V\subset E\setminus L\) with
\(V\cap\bar V=\varnothing\), let \(R(V)\) be the number of points of
\(L\) passing every test in \(V\).

\begin{lemma}\label{lem:count}
For \(t=|V|\), one has
\begin{align}
 tR(V)&\le q+2t\sqrt q,\label{eq:moment}\\
 R(V)&=2^{-t}q+o_t(q)\qquad\text{for fixed }t.\label{eq:fixed}
\end{align}
The error is uniform in the representatives.
\end{lemma}

\begin{proof}
For distinct \(u,v\in V\), the polynomial \(f_u f_v\) is monic
with four simple roots. The smooth completion of
\(Y^2=f_u(X)f_v(X)\) has genus one by the double cover formula,
with two rational points at infinity. Thus Hasse's bound\first{8}
gives
\[
 1+\sum_{x\in L}\eta_u(x)\eta_v(x)\le 2\sqrt q .
\]
For \(t>0\), sum \((\sum_{v\in V}\eta_v(x))^2\) over \(x\in L\).
The passing points contribute \(t^2 R(V)\), while the diagonal terms
sum to \(tq\) and the other terms to at most \(2t(t-1)\sqrt q\).
This gives \eqref{eq:moment}. The case \(t=0\) is immediate.
For \(q=3\) it also follows directly from \(R(V)\le q<2\sqrt q\).

Theorem~1.3 of Martin and Yip\refn{1} gives \eqref{eq:fixed} with
error at most \((2t-1)\sqrt q\) for \(t\ge1\). For completeness we
give the polynomial argument for the weaker estimate used in the
formal proof. Expand
\[
 R(V)=2^{-t}\sum_{x\in L}\prod_{v\in V}(1+\eta_v(x)).
\]
Each nonconstant term is a character sum for a product \(f\) of
distinct irreducible quadratics. It suffices to show that for each
sign \(\sigma\), the number \(R_\sigma\) of \(x\in L\) satisfying
\(f(x)^w=\sigma\), where \(w=(q-1)/2\), is at most \(q/2+o_t(q)\).
Indeed, \(R_++R_-=q\).

Fix an even integer \(m\ge2\), put \(M=2t\), \(v_0=m/2+1\) and
\(u_0=m(v_0+mM)+1\), and take \(q\) so large that \(u_0,m\le w\).
Following Stepanov's method,\first{9} form the auxiliary polynomial over \(E\),
\[
 P(X)=\sum_{\substack{b=0,1\\0\le i<u_0,\ 0\le j<v_0}}
             c_{bij}X^{i+qj}f(X)^{wb}.
\]
The displayed polynomials are linearly independent. At a simple root
\(\alpha\) of \(f\), translating \(X=\alpha+T\) preserves the span of
the distinct powers \(T^{i+qj}\), since \(X^q=\alpha^q+T^q\).
The order of a nonzero block with \(b=0\) therefore lies modulo \(q\)
in \([0,u_0-1]\). For \(b=1\) the interval shifts by \(w\) and is
disjoint from the first.

Let \(\partial^{[r]}A(X)=[T^r]A(X+T)\) be the Hasse derivative.
For \(0\le r<m\) the expression
\[
 G_{rbi}= f^r\partial^{[r]}(X^i f^{wb})/f^{wb}
\]
is a polynomial of degree at most \(i+rM\). Indeed, at most \(r\)
of the factors \(f\) are differentiated in any term. Impose the
polynomial identities
\(\sum_{b,i,j} c_{bij}\sigma^b X^jG_{rbi}=0\) for all such \(r\).
These cost at most \(m(u_0+v_0+mM)<2u_0v_0\) linear conditions,
so \(P\ne0\) is possible. At a counted point, the left side evaluates
to \(f(x)^r\partial^{[r]}P(x)\), since positive derivatives of \(X^{qj}\)
below order \(q\) vanish. Thus
\[
 mR_\sigma\le\deg P\le u_0-1+qm/2+Mw .
\]
Dividing by \(mq\) and letting first \(q\), then \(m\), tend to infinity
proves the assertion.
\end{proof}

The geometric assertion to be proved in Sections~\ref{sec:pairs}--\ref{sec:geometry}
is the following.

\begin{prop}[Finding a line]\label{prop:line}
For fixed \(k\ge1\) and all sufficiently large \(q\), every maximal
clique of size \(n>q/k\) has a reciprocal chart in which more than
\(4\lfloor\sqrt q\rfloor\) vertices lie in \(L\).
\end{prop}

\begin{proof}[Proof of Theorem~\ref{th:inverse} assuming Proposition~\ref{prop:line}]
In the chart given by the proposition, take \(V\) to contain one
representative of each conjugate pair meeting \(Z\setminus L\), chosen
from that intersection. Every point of \(L\) passing these tests
can be added to \(Z\), since \(L\) is a clique. Maximality gives
\eqref{eq:exact}. Consequently
\[
 4\lfloor\sqrt q\rfloor<R(V)\le n\le R(V)+2t .
\]
Equation~\eqref{eq:moment} gives \(t=O(\sqrt q)\), so
\(R(V)>q/k-O(\sqrt q)\). If \(t\ge4k\), retain just \(4k\) tests.
By \eqref{eq:fixed} at most \((2^{-4k}+o_k(1))q\) points can pass
them. This contradicts the preceding lower bound since \(2^{-4k}<1/k\).
Thus \(t<4k\). Applying \eqref{eq:fixed} to these finitely many
possible values of \(t\) gives
\[
 \left|n/q-2^{-t}\right|\le\frac{1}{b+k(k+1)}
\]
for large enough \(q\). If \(2^t\ge k+1\), the left side exceeds
\(1/k-1/(k+1)=1/(k(k+1))\). This proves both \(2^t\le k\)
and \eqref{eq:error}.
\end{proof}

\begin{prop}[Uniform approximation]\label{prop:finite}
For every positive integer \(k\), all sufficiently large odd prime
powers \(q\) satisfy both assertions
\begin{align*}
 &\text{for every }x\in\mathcal D_q\text{ there is an integer }t\ge0
       \text{ with } |x-2^{-t}|\le 1/k,\\
 &\text{for every integer }t\ge0\text{ there is }x\in\mathcal D_q
       \text{ with } |x-2^{-t}|\le 1/k .
\end{align*}
\end{prop}

\begin{proof}
If \(x>1/k\), apply Theorem~\ref{th:inverse} with \(b=k\).
Otherwise take \(t=k\), since \(2^{-k}\le1/k\).

For the other direction we include the construction to make
uniformity in \(t\) explicit. For fixed \(t\), choose \(t\) distinct
points \(v+c_i\) with \(v\notin L\) and \(c_i\in L\).
They form a clique \(V\), and no two are conjugate since
\(v-\bar v\) is nonzero and changes sign under conjugation.
Adjoin the \(R(V)\) common neighbors on \(L\), then extend to a
maximal clique. An additional exterior orbit would impose one more
test on all \(R(V)\) points. This is impossible for large \(q\) by
\eqref{eq:fixed} at \(t\) and \(t+1\), since the two main terms
differ by \(q/2^{t+1}\). The size of the extension is therefore
between \(R(V)\) and \(R(V)+2t\). This includes \(t=0\), when the
line itself suffices.

Take \(q\) large enough to realize the finitely many levels up to
\(4k\) within \(1/(2k)\). The same clique used for \(4k\) approximates
every later level within \(1/k\), as \(2^{-4k}\le1/(2k)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:limits}]
The set \(\mathcal D\) is closed. The first assertion of
Proposition~\ref{prop:finite} puts each subsequential limit within
\(1/k\) of \(\mathcal D\) for every \(k\). Conversely, for any fixed
level, use the second assertion with \(k\to\infty\) and successively
larger odd prime powers. Taking the level \(2^{-k}\) at step \(k\)
gives limit zero. At unused parameters one can choose the full line.
\end{proof}

\section{A curve through all the vertices}\label{sec:pairs}

Fix \(k\), take \(n=|S|>q/k\) and work over \(K=\overline E\).
Set \(y_z=z^q\), \(d=(q+1)/2\) and mark the points
\((z,y_z)\) for \(z\in S\). The square condition is equivalent to
\begin{equation}\label{eq:sym}
 (z-w)^d=(y_z-y_w)^d\qquad (z,w\in S),
\end{equation}
since \(d(q-1)=(q^2-1)/2\).

\begin{lemma}[Interpolation at pairs]\label{lem:curve}
There is a nonzero \(F\in K[X,Y]\) vanishing at all the marks,
with both degrees \(o_k(\sqrt q)\) uniformly in \(p\).
\end{lemma}

A direct count of coefficients of \(F\) falls short at these degrees.
We gain room by first constructing a relation on \(S\times S\), and
only then restricting it at a pole. This use of coefficient reduction
and poles draws on Cochrane's method for prime order\first{10} and its
adaptation in the gap theorem.\refn{6} The interpolation in
Lemmas~3.2--3.3 of that paper uses prime \(q\), and its Lemma~3.5
assumes a projection degree below \(p\). Here we count usable
derivatives digit by digit. In Section~\ref{sec:geometry} we choose
a separable projection without a degree restriction in terms of \(p\).

\subsection{A bound on the coefficient space}

Put \(h=2k\) and \(D=d+h-1\), so \(2D<hn\) and \(D<q\) for
large \(q\). For \(z,w\in S\) let \(P_{zw}(X)=(X-z)(X-w)\).
For any positive integer \(s\le q\), consider the polynomials
\begin{equation}\label{eq:poly}
 y_z^u y_w^v P_{zw}(X)^D,\qquad 0\le u,v<s.
\end{equation}
Each coefficient in \(X\) is viewed as a vector in \(K^{S\times S}\).

\begin{lemma}\label{lem:rank}
All coefficient vectors in \eqref{eq:poly} together span a space of
dimension at most \(4h^2s(e+2)q\).
\end{lemma}
\begin{proof}
Write \(G(T)=(T-Y)(T-Z)\) and
\(G(T)^d=\sum_{r=0}^{q+1}C_r(Y,Z)T^r\).
First bound the span of all \(Y^u Z^v C_r\), \(0\le u,v<s\).
For \(1\le r\le q+1\), let \(\ell=p^{\nu_p(r)}\).
The Hasse product rule gives
\[
 G^\ell\partial^{[\ell]}G^d =
 G^d\sum_{i=0}^{\ell}\binom di\binom d{\ell-i}
                  (T-Y)^{\ell-i}(T-Z)^i .
\]
In degree \(r-\ell\) in \(T\), the only occurrence of \(C_r\)
is \((YZ)^\ell\binom r\ell C_r\) on the left. Every other term
involves a lower coefficient multiplied by a polynomial of separate
degrees at most \(\ell\). The binomial coefficient is nonzero by
Lucas's rule, which follows by expanding
\((1+T)^r=\prod_i(1+T^{p^i})^{r_i}\) in base \(p\).

If \(u,v\ge\ell\), multiply the recurrence by
\(Y^{u-\ell}Z^{v-\ell}\) and descend in \(r\). Only the strips
\(u<\ell\) or \(v<\ell\) need be retained. A fixed value
\(\ell=p^i\) occurs at most \((q+1)/p^i\) times and costs at most
\(2sp^i\) vectors each time. Including \(r=0\), the resulting bound is
\[
 s^2+2s(e+1)(q+1)\le 4s(e+2)q .
\]
An ordinary first derivative alone would give no pivot at multiples
of \(p\).

Now \(P_{zw}^D\) is determined by its Hasse derivatives of orders
below \(h\) at all \(n\) vertices. Each polynomial in the kernel is
divisible by \(\prod_{a\in S}(X-a)^h\), whose degree \(hn\) exceeds \(2D\). Thus each
coefficient is a fixed linear combination of those data.
At a vertex \(a\), each derivative has a factor \(P_{zw}(a)^d\),
with residual degrees at most \(h-1\) separately in \(z,w\).
By \eqref{eq:sym} the factor equals \(G(y_a)^d\) at
\(Y=y_z,Z=y_w\). Multiplying the preceding span by the \(h^2\)
possible monomials in \(z,w\) proves the bound.
\end{proof}

\subsection{Supported orders and the choice of widths}\label{sec:digit}

Let
\[
 \mathcal R=\{0\le r<D:\tbinom Dr\not\equiv0\pmod p\},
 \qquad \theta=(p+1)/2 .
\]
We have \(|\mathcal R|\gg_h\theta^e\). Indeed, let \(p^a\) be the
least power at least \(2h+1\), so \(a\le e\) eventually. The low
block of \(D\) is \((p^a-1)/2+h<p^a\), and each higher digit is
\((p-1)/2\). If \(a=1\), the low digit allows at least \(\theta\)
choices. Otherwise \(p<2h+1\) and \(p^a< (2h+1)^2\), so taking only
the zero low block loses a bounded factor. Lucas's rule now gives
the assertion after discarding \(D\) itself.

Choose
\begin{equation}\label{eq:params}
 s=\left\lfloor\frac{12h^2(e+2)q}{|\mathcal R|}\right\rfloor+1,
 \qquad N=hs,\qquad
 J=\begin{cases}
 2N & e\le2,\\
 B+N & e\ge3,
 \end{cases}
\end{equation}
where \(B\) is the first power of \(p\) at least \(2(N+h)\).
Then \(s,J=o_k(\sqrt q)\). For \(e\le2\) this follows from
\(q/\theta^e\le4\). Otherwise \(J=O_h(ps)\). To see the uniform
saving, use \(\theta^2\ge4p/3\) to obtain
\[
 \frac{p^2q}{\theta^{2e}}
 \le \frac{64}{p}\left(\frac34\right)^{e-3}.
\]
Here the first three factors \(p/\theta^2\) are each at most
\(4/p\). Even after multiplication by \((e+2)^2\) the right side
tends to zero as \(p^e\to\infty\). In particular \(N<q\) and, in
the long block case, \(B\le q\) for all large \(q\).

There are polynomials \(c_{ruv}\in K[X]\) of degree below \(q\),
not all zero, with
\begin{equation}\label{eq:rel}
 \sum_{\substack{r\in\mathcal R\\0\le u,v<s}}
 c_{ruv}(X)y_z^u y_w^v\partial^{[r]}P_{zw}(X)^D=0
                      \qquad(z,w\in S).
\end{equation}
Indeed, derivatives and multiplication by \(X\) keep all coefficient
vectors within the span of Lemma~\ref{lem:rank}. The number of
scalar conditions is at most
\((q+2D)4h^2s(e+2)q<q|\mathcal R|s^2\), the number of unknowns.

\subsection{Reading the last derivative at a pole}

\begin{proof}[Completion of the proof of Lemma~\ref{lem:curve}]
Suppose no nonzero relation of bidegree at most \((J,s-1)\) exists.
Write \(A_{rv}(X,Y)=\sum_{u<s}c_{ruv}(X)Y^u\), setting it equal
to zero at unsupported orders. Take \(m\) maximal with some
\(A_{mv}\ne0\).

Fix \(z\in S\). The columns on \(w\in S\setminus\{z\}\) given by
\[
 (z-w)^{-j}y_w^v,\quad 0\le j<J,\quad 0\le v<s
\]
are independent. A dependence multiplied by \((z-w)^J\) gives
a nonzero polynomial in \(w,y_w\) also vanishing at the omitted
mark, since \(J-j\ge1\). Put \(U=X-z\), \(W=X-w\).
The columns \(W^{-j}y_w^v\) remain independent modulo \(U^J\),
as some full-column minor has nonzero constant term.

Multiply \eqref{eq:rel} by \(U^m/P_{zw}(X)^D\) and expand the
derivatives of the two factors. We get
\[
 \sum_{j=0}^m\sum_{v<s}\binom Dj U^j W^{-j} y_w^v
              \sum_{r=0}^m\binom D{r-j} U^{m-r} A_{rv}(X,y_z)=0,
\]
where out-of-range binomial coefficients are zero.
Terms with \(j\ge J\) disappear modulo \(U^J\). For each \(v\),
work now modulo \(U^N\) and put \(B_r=U^{m-r}A_{rv}(X,y_z)\).
Column independence gives divisibility by \(U^J\) for each scalar
coefficient of \(W^{-j}y_w^v\) above. Removing \(U^j\) leaves
divisibility by \(U^{J-j}\). Thus
\begin{equation}\label{eq:band}
 \sum_{r=0}^m\binom D{r-j}B_r=0
 \quad\text{if}\quad j+N\le J,\quad \binom Dj\ne0\text{ in }K.
\end{equation}
For \(j>m\) this holds trivially. Only \(m-N<r\le m\) can contribute.
We show that \(B_m=0\) in this quotient.

\Hd{A long digit block, \(e\ge3\).}
Choose just one row, \(j=m\bmod B\). The low and high digits of
\(m\) split between \(j\) and \(m-j\), so both
\(\binom Dj\) and \(\binom D{m-j}\) are nonzero.
For \(m-N<r<m\), either \(r<j\) or
\[
 (r-j)\bmod B=B-(m-r)>D\bmod B=(B-1)/2+h .
\]
In the second case at least one digit exceeds the corresponding
digit of \(D\). Thus every earlier term vanishes by Lucas's rule,
and \eqref{eq:band} isolates \(B_m\).

\Hd{A short block, \(e\le2\).}
Now \(N\) is bounded and \(p\) tends to infinity. The low digit
\(D\bmod p=(p-1)/2+h\) lies between \(N\) and \(p-N\). Use rows
\(0\le j\le l=\min(m,N-1)\) in \eqref{eq:band}.
Here is an elimination that works over the quotient ring.
If the active indices are in \([a,m]\) and we have rows
\(0\le j\le m-a\) with upper argument \(D'\), then the new
coefficients \((r-a)B_r\) satisfy rows \(0\le j<m-a\) with upper
argument \(D'+1\). Indeed,
\[
 (r-a)\binom{D'+1}{r-j}
  =(j-a)\binom{D'}{r-j}
     +(D'+1+j-a)\binom{D'}{r-j-1}.
\]
The first active index disappears. Starting at \(a=m-l\),
\(D'=D\), and repeating \(l\) times gives
\(\binom{D+l}{m}l!B_m=0\). Since \(l<p\) and adding \(l\) to \(D\)
causes no carry, the multiplier is a unit.

In both cases \((X-z)^N\) divides \(A_{mv}(X,y_z)\) for every \(v\)
and every \(z\). Pick \(v\) with \(A_{mv}\ne0\). Then
\(A_{mv}(X,X^q)\ne0\) because its coefficient blocks, each of length
\(q\), do not overlap. It has degree below \(qs\), yet vanishes to
order at least \(N\) at all \(n\) vertices, since
\(X^q-y_z=(X-z)^q\). This contradicts \(nN=n h s>qs\).
\end{proof}

\section{From the curve to a subfield line}\label{sec:geometry}

We prove Proposition~\ref{prop:line}. The first step selects an
irreducible component. The second shows that its projection has only
one sheet.

\Hd{A component with many marks.}
Factor \(F\) from Lemma~\ref{lem:curve} over \(K\), and let \(J,s-1\)
be its degree bounds. For a factor \(D_0\) of bidegree \((a,b)\),
apply the \(q\)-power map to its coefficients and interchange its
variables. The resulting factor of the transformed polynomial
contains the same marks, since \(z^{q^2}=z\).
If the two curves differ, their intersection has at most \(a^2+b^2\)
points by the intersection formula on
\(\mathbb P^1\times\mathbb P^1\). Summed over distinct factors this
costs at most \(J^2+(s-1)^2=o_k(q)\) marks.
Every remaining component has bidegree \((f,f)\) with \(f>0\).
If each carried at most \(10f\sqrt q\) marks, their total contribution
would be at most \(10(s-1)\sqrt q=o_k(q)\), contrary to \(n>q/k\).
Fix such a component \(C\) with \(M>10f\sqrt q\) marks.

\begin{lemma}[Rigidity of a component]\label{lem:rigid}
Under these conditions, \(f=1\) for all sufficiently large \(q\).
\end{lemma}

\begin{proof}
Take two copies of the smooth projective model of \(C\).
Use \(X,Y\) for the coordinate functions on the first, moving copy
and \(u,v\) on the second, indexing copy. Each coordinate has pole
divisor of degree \(f\), by the degree of the opposite variable in
the irreducible equation. Choose one preimage of each mark on each copy, even at a singular
mark. Write \(V_i\) for the restrictions of polynomials
in \(u,v\) of separate degrees at most \(i\). For \(i\ge f\),
\[
 L_i=\dim V_i=(i+1)^2-(i-f+1)^2=f(2i+2-f).
\]
Indeed the kernel consists of multiples of the equation of \(C\).
A nonzero element of \(V_i\) has at most \(2if\) zeros, counted with
multiplicities, by its pole divisor. This holds also after scalar
extension, as \(K\) is algebraically closed.

\Hd{A relation on the indexing copy.}
Put \(m=\lfloor\sqrt q\rfloor\), \(j=\lfloor m/2\rfloor\),
\(w=(q-1)/2\), and \(H=(X-u)(Y-v)\). Since \(f=o_k(\sqrt q)\),
we have \(m-j\ge f\) for large \(q\). Evaluation at the \(M\) marks
is injective on \(V_{2m+1}\), as \(M>2(2m+1)f\).
We claim that over the moving function field \(K(C)\) there exist
\(A,B\in V_m\otimes_K K(C)\), \(A\ne0\), such that
\begin{equation}\label{eq:kernel}
                     H^w A=B
           \qquad\text{at every indexing mark}.
\end{equation}

Use the moving determinant from the gap argument.\refn{6}
Form the matrix whose two blocks evaluate \(H^w V_m\) and \(V_m\)
on the indexing marks, in fixed bases. A kernel vector gives
\eqref{eq:kernel}, since the second block is injective. As \(M>10f\sqrt q>2L_m\) for large \(q\), we may take any
full-column minor.
Its pole divisor on the moving copy is bounded by \(wL_m\) times
the sum of the pole divisors of \(X,Y\), of total degree \(2fwL_m\).

At a moving mark \(P\), write \(H_0=(X(P)-u)(Y(P)-v)\).
Use a basis of \(V_m\) extending a basis of \(H_0^j V_{m-j}\) in
the first block. This is a constant change of basis for the order
calculation at \(P\), and multiplication by \(H_0^j\) is injective.
For a column from \(H_0^j U\), subtract from it the second-block
combination representing
\[
 U\sum_{i=0}^{j-1}\binom wi (H-H_0)^i H_0^{j-i}.
\]
The separate degrees in \(u,v\) are at most \(m\). At a different
indexing mark we have \(H_0^w=1\) by square adjacency. The expression
subtracted is therefore the expansion of \(UH_0^j H^w\) through
degree \(j-1\) in \(H-H_0\) there. At the identical mark both
expressions are identically zero. Since \(H-H_0\) vanishes at \(P\),
every modified column has order at least \(j\).
The column subtractions leave the determinant unchanged, and the
basis change scales it by a nonzero constant. Its order is therefore
at least \(jL_{m-j}\) at each chosen moving point. But
\[
                    M j L_{m-j}> 2fw L_m
\]
for large \(q\), since \(j/\sqrt q\to1/2\) and
\(L_{m-j}/L_m\to1/2\). All these minors vanish identically, proving
\eqref{eq:kernel}.

\Hd{An odd order on a generic fiber.}
Square \eqref{eq:kernel} and multiply by \(H\). At indexing marks
\(u^q=v\) and \(v^q=u\), so injectivity on \(V_{2m+1}\) extends
the resulting equality to the whole indexing curve,
\begin{equation}\label{eq:parity}
          (X-u)(Y-v)B^2=(X^q-v)(Y^q-u)A^2 .
\end{equation}
At least one partial derivative of the irreducible equation is
nonzero, since otherwise it would be a \(p\)-th power over the perfect
field \(K\). Exchanging coordinates on both copies if necessary,
we may take the projection \(u\) to be separable.

Over an algebraic closure of \(K(C)\), the generic fiber \(u=X\)
consists of \(f\) simple points, with distinct finite \(v\)-coordinates.
Indeed the defining polynomial in \(v\) has degree \(f\) and is
separable over \(K(u)\), and \(X\) is transcendental over \(K\).
The factor \(Y^q-u\) there is nonzero since \(Y^q\) and \(X\) have
pole degrees \(qf\) and \(f\). Nor can \(X^q-v\) vanish at such a
point. Otherwise the defining polynomial would vanish at
\((X,X^q)\), hence identically on the graph \(v=u^q\), impossible
for an irreducible curve of bidegree \((f,f)\) with \(f<q\).

At a point with \(v\ne Y\) the left side of \eqref{eq:parity} has
odd order and the right side even order. Both functions are nonzero
since \(A\ne0\). Thus every point above \(X\) has \(v=Y\).
The distinctness of the \(v\)-coordinates forces \(f=1\).
\end{proof}

\begin{proof}[Completion of the proof of Proposition~\ref{prop:line}]
An irreducible equation of bidegree \((1,1)\) gives
\(z^q=T(z)\) at the \(M\) marks for a fractional linear transformation
\(T\) over \(K\). Its determinant is nonzero by irreducibility.
Choose one marked vertex \(a\). For each other marked vertex, write
\(x=I_a(z)\). Then
\[
                   x^q=\frac{1}{T(a+1/x)-a^q}.
\]
The fractional linear map on the right fixes infinity because
\(T(a)=a^q\). Thus \(x^q=\alpha x+\beta\) on these \(M-1\) points
with the same \(\alpha\ne0,\beta\). Taking two of them as normalizing
points in \eqref{eq:chart}, every resulting ratio of differences is
fixed by the \(q\)-power map. All \(M-1>4\lfloor\sqrt q\rfloor\)
points therefore land in \(L\).
\end{proof}

\section*{Formal proofs}
\pdfbookmark[1]{Formal proofs}{proofs}
\begin{center}\small
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Proof links\\
\midrule
Theorem~\ref{th:limits} & \href{https://github.com/CARL-JOSEPH-LEE/paley-density-spectrum/blob/1b46904f2966e65e516a6ed39e77456cac980e23/Limits.lean\#L8-L13}{Limit points} $\cdot$ \href{https://github.com/CARL-JOSEPH-LEE/paley-density-spectrum/blob/1b46904f2966e65e516a6ed39e77456cac980e23/Limits.lean\#L52-L89}{Martin--Yip for squares}\\
Theorem~\ref{th:inverse} & \href{https://github.com/CARL-JOSEPH-LEE/paley-density-spectrum/blob/91b9b5c929742d9116f362e8ef491c0f4aad610e/Structure.lean\#L22-L23}{Chart} $\cdot$ \href{https://github.com/CARL-JOSEPH-LEE/paley-density-spectrum/blob/91b9b5c929742d9116f362e8ef491c0f4aad610e/Structure.lean\#L194-L213}{Inverse theorem}\\
 & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L2602-L2611}{Line part} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L2452-L2460}{Moment bound} $\cdot$ \href{https://github.com/CARL-JOSEPH-LEE/paley-density-spectrum/blob/91b9b5c929742d9116f362e8ef491c0f4aad610e/Structure.lean\#L145-L164}{Coarse bound} $\cdot$ \href{https://github.com/CARL-JOSEPH-LEE/paley-density-spectrum/blob/91b9b5c929742d9116f362e8ef491c0f4aad610e/Structure.lean\#L168-L190}{Final bound}\\
Lemma~\ref{lem:count} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Quartic.lean\#L570-L594}{Quartic bound} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L2316-L2355}{Second moment}\\
 & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L2007-L2047}{Auxiliary polynomial} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L2087-L2112}{Cancellation} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L2197-L2238}{Expansion}\\
Proposition~\ref{prop:line} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L2803-L2809}{Maximality} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L2819-L2848}{Change of chart} $\cdot$ \href{https://github.com/CARL-JOSEPH-LEE/paley-density-spectrum/blob/91b9b5c929742d9116f362e8ef491c0f4aad610e/Structure.lean\#L60-L105}{Marked line}\\
Proposition~\ref{prop:finite} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L2672-L2697}{Extension} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L2701-L2723}{Construction} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L2939-L2955}{Exclusion} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L2962-L3005}{Both directions}\\
Lemma~\ref{lem:curve} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L639-L673}{Columns} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L676-L721}{Short block} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L866-L900}{Recovery}\\
 & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L766-L791}{Isolation} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L723-L764}{Frobenius} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L902-L944}{Contradiction}\\
 & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L1021-L1051}{Growth} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L1279-L1325}{Degrees} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/Density.lean\#L86-L130}{Component}\\
Lemma~\ref{lem:rank} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L147-L199}{Recurrence} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L276-L333}{Strips} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L356-L392}{Interpolation} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L454-L469}{Transfer}\\
Equation~\eqref{eq:rel} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L510-L579}{Dependence} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L1111-L1152}{Orders} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L1178-L1266}{Widths}\\
Lemma~\ref{lem:rigid} & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/SignedCurve.lean\#L997-L1054}{Determinant} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/SignedCurve.lean\#L1070-L1120}{Identity} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L1602-L1651}{Generic fiber} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap/SignedCurve.lean\#L1193-L1239}{Widths}\\
 & \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L1690-L1707}{Projection} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L1711-L1773}{Rigidity} $\cdot$ \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/f9c28ccd980e948512fae368988c79c3be4245ca/lean/Conjectures/ArxivProblems/PaleyDensitySpectrum.lean\#L1777-L1816}{Concentration}\\
\bottomrule
\end{tabular}
\end{center}
\noindent The \href{https://github.com/CARL-JOSEPH-LEE/paley-density-spectrum}{companion repository}
contains the sources, the fixed Lean~4.36.0 environment and an
\href{https://github.com/CARL-JOSEPH-LEE/paley-density-spectrum/blob/1b46904f2966e65e516a6ed39e77456cac980e23/Audit.lean\#L1-L33}{axiom audit} for the project theorems.

\Hd{Reading the index.} The Goldbach proof uses the \href{https://github.com/CGandGameEngineLearner/goldbach-proofs/blob/4f1c25f617096d6531fac60acbbfe4bd595a7665/lean/Conjectures/ArxivProblems/PaleyCliqueGap.lean\#L25-L31}{earlier gap theorem} for the top interval.
The argument above treats that interval together with the others.
For Lemma~\ref{lem:curve}, Lean proves the finite degree inequalities
needed to find a component with many marks. It sums several orders of
vanishing in the determinant estimate
and uses polynomial divisibility on the generic fiber. The proof here
uses a single block of columns and orders on curves.
Proposition~\ref{prop:finite} uses
\(k\,|2^t n-q|\le 2^t q\) to clear denominators.
In Theorem~\ref{th:inverse} the multiplier is \(b\), independently of \(k\).

\Hd{Acknowledgments.}
I thank Our Goldbach Community for the proof infrastructure.
The question and the construction are due to the works cited above.
I am particularly grateful to Greg Martin and Chi Hoi Yip for framing
the converse problem and to Albert Cochrane for the interpolation ideas
that motivated the argument at a pole.

\Hd{Use of AI.}
OpenAI Codex was used extensively to develop the mathematical argument,
write and check the Lean proofs, search the literature, and draft and
revise this paper. Separate AI agents reviewed the manuscript. Lean
checks the formal statements. Historical attribution and the match
between the exposition and those statements require separate judgment.

\section*{References}
\pdfbookmark[1]{References}{refs}
\begingroup
\small
\newcommand{\bibentry}[2]{\par\smallskip\noindent\hangindent=2.15em
\makebox[2.15em][l]{\hypertarget{ref#1}{[#1]}}#2\par}
\bibentry{1}{G. Martin and C. H. Yip,
\href{https://doi.org/10.1090/proc/17035}{Distribution of power residues
over shifted subfields and maximal cliques in generalized Paley graphs},
\emph{Proc. Amer. Math. Soc.} \textbf{153} (2025), 109--124. \href{https://personal.math.ubc.ca/~gerg/papers/downloads/DPRSSMCGPG.pdf\#page=15}{Conjecture~6.4, p.~123}.}
\bibentry{2}{J. W. P. Hirschfeld and T. Sz\H onyi,
\href{https://doi.org/10.1016/S0195-6698(13)80101-1}{Constructions
of large arcs and blocking sets in finite planes},
\emph{European J. Combin.} \textbf{12} (1991), 499--511.}
\bibentry{3}{T. Sz\H onyi, \href{https://doi.org/10.1007/BF01204725}{Note
on the existence of large minimal blocking sets in Galois planes},
\emph{Combinatorica} \textbf{12} (1992), 227--235.}
\bibentry{4}{A. Blokhuis,
\href{https://doi.org/10.1016/1385-7258(84)90036-2}{On subsets of
\(\mathrm{GF}(q^2)\) with square differences},
\emph{Indag. Math. (Proc.)} \textbf{87} (1984), 369--372.}
\bibentry{5}{R. D. Baker, G. L. Ebert, J. Hemmeter and A. Woldar,
\href{https://doi.org/10.1016/S0378-3758(96)00006-7}{Maximal cliques in
the Paley graph of square order}, \emph{J. Statist. Plann. Inference}
\textbf{56} (1996), 33--38.}
\bibentry{6}{Z. Li, \href{https://hexagonmath.org/2612.12340v1}{The clique gap in Paley graphs of square order}, Hexagon preprint 2612.12340v1 (2026).}
\bibentry{7}{A. E. Brouwer, S. Goryainov, L. Shalaginov and C. H. Yip,
\href{https://doi.org/10.1007/s10623-026-01850-w}{Cliques in Paley
graphs of square order and in Peisert graphs}, \emph{Des. Codes Cryptogr.}
\textbf{94} (2026), article 101.
\href{https://arxiv.org/pdf/2503.09914\#page=3}{Preprint, Sections~1.4 and~1.6}.}
\bibentry{8}{J. H. Silverman,
\href{https://doi.org/10.1007/978-0-387-09494-6}{\emph{The Arithmetic
of Elliptic Curves}}, second edition, Graduate Texts in Mathematics
\textbf{106}, Springer, 2009, Theorem~V.1.1.}
\bibentry{9}{S. A. Stepanov,
\href{https://doi.org/10.1070/IM1969v003n05ABEH000834}{On the number of points of a hyperelliptic curve over a finite prime field},
\emph{Math. USSR-Izv.} \textbf{3} (1969), 1103--1114.}
\bibentry{10}{A. Cochrane, \href{https://arxiv.org/abs/2612.36673}{Breaking
the square-root barrier for Paley cliques and bilinear character sums},
arXiv:2612.36673 (2026), Sections~3--4.}
\endgroup
\end{document}